\documentclass[10pt]{article}
\usepackage[a4paper,margin=1.8cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\usepackage{amsmath}
\usepackage{array}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\ZENODODOI}{\href{https://doi.org/10.5281/zenodo.25184124}{doi:10.5281/zenodo.25184124}}

\begin{document}
\begin{center}
{\Large\bfseries A census of connected sparse linear F7-free 3-graphs\\
on at most 13 vertices, with transversal numbers\par}
\vspace{4pt}
Rustam Salavatov \quad {\small SuperDuperAI Corp. (PBC)\ \quad ORCID 0009-0002-1620-1897}\\[2pt]
{\small 24 December 2026, version 2. Version 1 was posted on 18 December 2026.}
\end{center}

\begin{abstract}
We enumerate the connected sparse linear F7-free 3-graphs on at most 13 vertices up to isomorphism.
There are 2,602,464 such graphs, including the single edge.
For each graph with at least two edges we give its transversal number and two further invariants of its minimum transversals.
Independent scripts recompute the invariants by exhaustive search and test completeness by a separate enumeration of incidence graphs.
Every graph in the census satisfies both Turcotte's inequality I11 and our inequality J13.
The two inequalities have the same equality cases in this range, namely the single edge and five graphs on 10 vertices with 7 edges and transversal number 4.
The data and checking scripts are on Zenodo.
\end{abstract}

\section{Class C and the two inequalities}

A 3-graph $H$ has edges of size three. Write $n$ for the number of vertices in at least one edge,
$m$ for the number of edges and $c$ for the number of components.
A transversal is a set of vertices meeting every edge. Its minimum possible size is the transversal number $\tau$.

Class $C$ consists of the linear, $F_7$-free, sparse 3-graphs.
A 3-graph is \emph{linear} if any two distinct edges meet in at most one vertex.
It is \emph{$F_7$-free} if no seven distinct vertices can be labelled so as to carry all five edges
$012,034,056,135,246$, where each string denotes a triple. Extra edges on these vertices are allowed.
This $F_7$ is not a subconfiguration of the Fano plane: its edges $135$ and $246$ are
disjoint, whereas any two Fano lines meet.

A 3-graph is \emph{sparse} if every vertex set $X$ with $|X|\ge 2$ contains at most $|X|-2$ edges.
Equivalently, every nonempty set $S$ of edges satisfies $|S|\le |V(S)|-2$, where $V(S)$ is their union.
Apply the vertex bound to $V(S)$ in one direction and the edge bound to all edges in $X$ in the other
(the case of no edges is immediate).

These properties hold for the hypergraph of three-term progressions of a $(4,5)$-set
in Erd\H{o}s problem~757~\cite{erdos}.
The progression hypergraph is due to Gy\'arf\'as and Lehel~\cite{gl}.
They state its linearity and the bound $m\le n-2$ without proof.
They prove that it is $F_7$-free~\cite[Prop.~2.6]{gl}.
Ma and Tang~\cite{ma} prove the bound in Lemma~2.4, extending it to weak Sidon sets, and linearity in Lemma~2.5.
They recall the $F_7$-freeness result of Gy\'arf\'as and Lehel as Lemma~5.2.
Applying the bound to the progression hypergraph of every subset gives sparsity on every vertex set.
We consider the inequalities
\[
  \mathrm{I11}\qquad 11\tau\le 3n+2m
  \qquad\qquad
  \mathrm{J13}\qquad 13\tau\le 3n+3m+c .
\]
Neither inequality implies the other. For connected graphs J13 gives the smaller bound
on $\tau$ exactly when $7m+11<6n$. At $(n,m)=(14,7)$ I11 allows $\tau=5$ and J13 does not.
At $(16,14)$ J13 allows $\tau=7$ and I11 does not.
Since $\tau$, $n$ and $m$ add over components, the census also determines these quantities for any graph
in $C$ whose components each have at most 13 vertices.

\paragraph{Status of the two inequalities as of 23 December 2026.}
H.~Turcotte proposed I11 for progression hypergraphs. His certificates verify it on $C$ for $n\le 27$~\cite{turcotte}.
On 13 December 2026 Pan Arabica Systems stated a Lean proof of I11 on all of $C$~\cite{pan}.
We replayed it independently on 16 December (v1.10.0)~\cite{panreplay}.
The hypotheses of \texttt{PA757.sparse\_inequality} agree with the definition of $C$.

We announced the conjecture J13 for linear $F_7$-free 3-graphs on 7 December 2026
(release v1.6.0, 23:21 UTC)~\cite{salavatov}.
R.~Iqbal proves J13 in Lean on linear $F_7$-free 3-graphs with no 3-regular subconfiguration~\cite{iqbal}.
We replayed that proof independently (v1.7.0)~\cite{replay}.
The clean build used only standard axioms. We ran \texttt{leanchecker} on every module
and checked the proof with a second kernel.
Iqbal's hypotheses hold for $C$. A 3-regular subconfiguration on $k$ vertices has $k$ edges, which sparsity forbids.

\section{The census}

The census files omit the single edge, which has $n=3$ and $m=1$.
The first two tables count the remaining 2,602,463 isomorphism classes by number of vertices and by number of edges, respectively.

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrrr@{}}
\toprule
$n$ & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & Total \\
\midrule
Graphs & 1 & 2 & 5 & 12 & 70 & 517 & 6,516 & 114,048 & 2,481,292 & 2,602,463 \\
\bottomrule
\end{tabular*}

\medskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrrr@{}}
\toprule
$m$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 \\
\midrule
Graphs & 1 & 3 & 10 & 36 & 205 & 1,288 & 9,282 & 67,912 & 442,283 & 2,081,443 \\
\bottomrule
\end{tabular*}
\end{center}

\noindent
The files \texttt{census/mMM.jsonl.gz} group the records by edge count \texttt{MM}.
Each line is a JSON object with fields \texttt{n}, \texttt{m}, \texttt{tau}, \texttt{free}, \texttt{maxwit} and \texttt{edges}.
The first five fields must be JSON integers.
The edge list uses triples of arbitrary vertex labels from $0$ to $n-1$.
The field \texttt{tau} gives $\tau$ and \texttt{free} counts vertices in no minimum transversal.

For a pair $\{a,b\}$ of vertices in no common edge, count vertices $u\notin\{a,b\}$ that lie in some minimum transversal.
Count $u$ only if no minimum transversal contains both $u$ and $a$, and none contains both $u$ and $b$.
The field \texttt{maxwit} is the maximum of this count over all such pairs.

\paragraph{Joint counts including the single edge.}
For each record in the released census files we incremented one cell in each table,
using the fields \texttt{n}, \texttt{tau} and \texttt{m}. We then added the single edge
at $(n,m,\tau)=(3,1,1)$. The source archive for this note includes
\texttt{joint-counts.json}, with arrays \texttt{by\_ntau} and \texttt{by\_nm}
indexed directly by $n$ and then by the column value. Rows end at their last nonzero entry; blank cells are zero.
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
$n/ \tau$ & 1 & 2 & 3 & 4 & 5 \\
\midrule
3 & 1 &  &  &  &  \\
4 & 0 &  &  &  &  \\
5 & 1 &  &  &  &  \\
6 & 0 & 2 &  &  &  \\
7 & 1 & 4 &  &  &  \\
8 & 0 & 7 & 5 &  &  \\
9 & 1 & 12 & 57 &  &  \\
10 & 0 & 21 & 418 & 78 &  \\
11 & 1 & 31 & 2,628 & 3,856 &  \\
12 & 0 & 47 & 12,504 & 101,276 & 221 \\
13 & 1 & 67 & 54,881 & 2,082,972 & 343,371 \\
\bottomrule
\end{tabular*}
\end{center}
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrrrr@{}}
\toprule
$n/ m$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 \\
\midrule
3 & 1 &  &  &  &  &  &  &  &  &  &  \\
4 & 0 &  &  &  &  &  &  &  &  &  &  \\
5 & 0 & 1 &  &  &  &  &  &  &  &  &  \\
6 & 0 & 0 & 1 & 1 &  &  &  &  &  &  &  \\
7 & 0 & 0 & 2 & 2 & 1 &  &  &  &  &  &  \\
8 & 0 & 0 & 0 & 3 & 5 & 4 &  &  &  &  &  \\
9 & 0 & 0 & 0 & 4 & 11 & 26 & 29 &  &  &  &  \\
10 & 0 & 0 & 0 & 0 & 11 & 54 & 158 & 294 &  &  &  \\
11 & 0 & 0 & 0 & 0 & 8 & 61 & 359 & 1,555 & 4,533 &  &  \\
12 & 0 & 0 & 0 & 0 & 0 & 41 & 427 & 3,387 & 20,818 & 89,375 &  \\
13 & 0 & 0 & 0 & 0 & 0 & 19 & 315 & 4,046 & 42,561 & 352,908 & 2,081,443 \\
\bottomrule
\end{tabular*}
\end{center}

\paragraph{Equality cases.}
The I11 slack $3n+2m-11\tau$ is nonnegative throughout the census.
It is at most 2 for 431 census graphs (432 with the single edge).
It is zero precisely for the single edge and five graphs with $(n,m,\tau)=(10,7,4)$.
We call a connected graph J13-tight if $13\tau=3n+3m+1$.
Through $n=13$, J13 holds with equality on exactly these same six graphs.
The file \texttt{tight/tight\_in\_c.jsonl} records $n$, $m$ and the edges for the 16 known connected J13-tight graphs in $C$.
They comprise these six and ten with $(n,m,\tau)=(17,13,7)$.
The ten are also tight for I11, since $11\cdot 7=3\cdot 17+2\cdot 13$. We make no classification claim beyond 13 vertices.

\paragraph{Beyond the census.}
For $\tau\le 7$ and $n\ge 14$, connectivity ($n\le 2m+1$) and I11 leave exactly four cells
$(n,m,\tau)$ in which J13 would fail:
\[
 (14,7,5),\quad (16,9,6),\quad (17,8,6),\quad (19,10,7).
\]
They contain no connected graph in $C$ by Iqbal's theorem.
A connected graph with $\tau=7$ is J13-tight exactly when $n+m=30$. Here $(16,14,7)$ violates I11,
$(17,13,7)$ contains the ten graphs above and $n\le 2m+1$ fails for $m\le 9$, which leaves
\[
 (18,12,7),\quad (19,11,7),\quad (20,10,7).
\]
Separate exhaustive searches, each run once, found no connected graph in $C$ in the first three cells
of the first display and in these three tight cells (\texttt{empty\_cells.json}).
We did not search $(19,10,7)$. For the three tight cells we have no independent check.

\section{Generation}

Starting from a single edge, we added one edge at a time on zero, one or two new vertices.
We kept only children in $C$. We checked for copies of $F_7$ through the new edge and tested sparsity
on edge sets containing it. A canonical form based on colour refinement and individualisation removed
isomorphic copies. We used the Rust module \texttt{domain::census} in \texttt{j13nn}.
A separate Python implementation gave the same graph counts and the same multisets of
$(n,\tau,\texttt{free},\texttt{maxwit})$ at every level through $n=11$.

\section{Independent checks}

Neither checking script shares code with the generator. Both use nauty~\cite{mckay}.

\paragraph{Records and isomorphism.}
For each census record, \texttt{check\_census.py} checks $5\le n\le 13$ and matches $m$ to the file name and edge count.
It checks that the edges are distinct triples whose union is
exactly $\{0,\ldots,n-1\}$. It checks connectivity, linearity and $F_7$-freeness, and tests sparsity
over all $2^m$ edge subsets. It recomputes \texttt{tau}, \texttt{free} and \texttt{maxwit} over all $2^n$
vertex subsets. It uses \texttt{pynauty} 2.8.8.1 to compute a canonical certificate for each vertex-edge
incidence graph and checks for duplicate certificates.

The script tests both inequalities and their equality cases. In full mode it compares the counts by $n$ and by $m$
with both complete tables in \texttt{counts.json} and prints the joint counts by $(n,m)$.
It checks the tight list for the prescribed counts, connectivity, membership in $C$, equality in J13
and pairwise nonisomorphism. In full mode it checks that each census equality set has exactly the
five certificates from the $(10,7)$ entries of the tight list.
The full check of 2,602,463 graphs took 16 minutes on 3 cores. It found 0 failing graphs and 0 duplicate certificates.

\paragraph{Completeness.}
For $5\le n\le 13$, \texttt{complete\_census.py} uses \texttt{genbg} from nauty 2.8.9 to enumerate
connected linear 3-graphs with $m\le n-2$ edges as bipartite incidence graphs.
Connectivity gives $n\le 2m+1$, so the range is $\lfloor n/2\rfloor\le m\le n-2$. The single edge is separate.
Each edge node has degree three, and no two edge nodes share two neighbours.
For $n=5,\ldots,13$ the counts before filtering were
1, 2, 6, 13, 80, 586, 7,373, 128,079 and 2,791,392, respectively.
After filtering for $C$, the certificate sets matched the census for every $(n,m)$ in this range.
The run for $n=11,12,13$ took 14 minutes on 3 cores.

\paragraph{Test with altered data.}
In a copy of the data we duplicated a graph under a relabelling and changed one value of $\tau$.
The isomorphism check detected the duplicate and the transversal check detected the changed value.
The script also rejected an empty tight file and an edge with four entries, \texttt{[0,1,2,0]}.
It rejected \texttt{true} for \texttt{tau}. In full mode it rejected extra keys in both count tables.

\paragraph{Inputs.}
Our generator \texttt{j13nn} supplied the census records.
Our J13 announcement~\cite{salavatov} supplied the ten graphs with $(n,m,\tau)=(17,13,7)$.
For each of these graphs the script checks membership in $C$ and recomputes $\tau$ over all $2^{17}$ vertex subsets.
We treat nauty and \texttt{genbg} as trusted, unchecked inputs.
The six searched cells lie outside the census.

\section{Availability}

The Zenodo deposit (\ZENODODOI{}) contains the data under CC BY 4.0 and the scripts under the MIT licence.
The file \texttt{SHA256SUMS} gives checksums for the other files.
The release omits the generator \texttt{j13nn}. The generator's commit is recorded (\texttt{531324e}).
The scripts require Python 3.10 or later, NumPy and \texttt{pynauty}. The completeness check also needs \texttt{genbg}.
The release folder is
\url{https://github.com/fortunto2/discovery-lab-results/tree/main/results/5b-census-class-c}.

\paragraph{Acknowledgement of provenance.}
The data, checks and text were produced with AI agents (Claude, Anthropic, and GPT-6.3 Astra, OpenAI)
under the author's direction.


\begin{thebibliography}{GL}\footnotesize\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\bibitem[GL]{gl} A.~Gy\'arf\'as and J.~Lehel. Linear sets with five distinct differences among any four elements.
\emph{J. Combin. Theory Ser. B} 64 (1995), 108--118.
\bibitem{ma} Ma and Tang. \href{https://arxiv.org/abs/2602.23282}{arXiv:2602.23282}.
\bibitem{turcotte} H.~Turcotte.
\href{https://github.com/hturcotte1/Erdos-757/blob/48c36b7990bd28510b403109d0d089aa27cad489/kb/notes/i11_conjecture.md}{I11 note, \texttt{hturcotte1/Erdos-757}, commit \texttt{48c36b7}}.
\bibitem{pan} Pan Arabica Systems.
\href{https://github.com/PanoramicaSystems/erdos757-six-elevenths/tree/8f4f3ed635f7b1f996ab4d9cc7864fc12bce25f1}{\texttt{PanoramicaSystems/erdos757-six-elevenths}, commit \texttt{8f4f3ed}}.
\bibitem{iqbal} R.~Iqbal.
\href{https://github.com/abdulrahimiqbal/verified-world-records/tree/00d4e4acac99c86358b61959a5b7b0019b10a453/examples/erdos757_5b_seven_thirteenths}{\texttt{verified-world-records}, commit \texttt{00d4e4a}}.
\bibitem{salavatov} R.~Salavatov.
\href{https://github.com/fortunto2/erdos-757-sidon45/releases/tag/v1.6.0}{\texttt{erdos-757-sidon45}, release v1.6.0}.
\bibitem{replay} R.~Salavatov.
\href{https://github.com/fortunto2/erdos-757-sidon45/releases/tag/v1.7.0}{\texttt{erdos-757-sidon45}, release v1.7.0}.
\href{https://github.com/fortunto2/discovery-lab-results/tree/main/results/5b-verify-iqbal-7-13}{Independent replay of Iqbal's Lean proof}.
\bibitem{panreplay} R.~Salavatov.
\href{https://github.com/fortunto2/erdos-757-sidon45/releases/tag/v1.10.0}{\texttt{erdos-757-sidon45}, release v1.10.0}.
\bibitem{mckay} B.~McKay and A.~Piperno. Practical graph isomorphism II.
\emph{J. Symbolic Comput.} 60 (2014), 94--112.
\bibitem{erdos} Erd\H{o}s problem 757. \url{https://www.erdosproblems.com/757}.
\end{thebibliography}
\end{document}